\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{lmodern}
\usepackage{needspace}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Feedback or Recording? A Discrete Threshold and the Cost of Distinguishability},
  pdfauthor={Viktor Diakin (Viramelis)},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Feedback or Recording? A Discrete Threshold and the Cost of
Distinguishability}
\author{Viktor Diakin (Viramelis)}
\date{December 7, 2026 -- manuscript version 1.1}

\begin{document}
\maketitle
\begin{abstract}
We study minimax distinguishability between a causal response and a
recording under a hidden intervention, a bounded number of mismatched
coordinates, and partial parity observations. With a completely hidden
sign, exact imitation is equivalent to the existence of a \(d\)-wise
uniform distribution on the Boolean ball of radius \(s\). We obtain an
exact rational critical radius for all \(1\le d\le n\). For fixed \(d\),
at the last distinguishable step, the required number of pairs is of
order \(n^{p+1}/h_n^2\), where \(p\) is the largest odd integer not
exceeding \(d\) and \(h_n\) is the distance from the admissible radius
to the unrounded threshold. For example, at \((n,d,s)=(9,5,7)\), exactly
4,418,917 pairs are required for 95\% power at a 5\% false-alarm level;
at \(s=8\), exact imitation is possible in the single-read protocol.
Blocks of repeated readings extend the accessible order when a mask is
shared. For probabilistic mask persistence we obtain exact power: at
\((9,5,8)\) with a 30\% change probability, 64 blocks are needed with a
fixed set and 18 with fresh random selection. With independent hints of
informativeness \(\eta=0.5\), these numbers are 429 and 41. For an
arbitrary finite joint hint channel, a linear program on the observation
tree determines exact finite-sample power. Two channels with the same
75\% product-guessing accuracy give imitation thresholds of 49.375\% and
98.75\%; even the same threshold and guessing accuracy do not determine
finite-sample power. The results hold in the explicitly specified model
and do not establish the presence of subjective experience.
\end{abstract}

\subsection{1. Experiment}\label{experiment}

Each individual pair is subject to a hard bound on the number of hidden
mismatches.

Fix \(1\le d\le n\) and \(0\le s\le n\). In each trial,
\(X_0,\dots,X_n\) are fresh independent fair signs. The source of hidden
mismatch generates a subset \(E\subseteq\{1,\dots,n\}\) with
\(|E|\le s\). Conditional on previous observations, the law of \(E\) is
fixed before the fresh choice of \(A,R\) and is independent of the
current states and the observer's private randomization. The observer
chooses a nonempty \(A\subseteq\{1,\dots,n\}\) with \(|A|\le d\) and a
sign \(R\). In the first copy, \(U=X_0\prod_{i\in A}X_i\) is read; in
the second, the sign of coordinate zero is multiplied by \(R\) and the
coordinates in \(E\) are flipped. Thus,

\[
 V=R U(-1)^{|E\cap A|},\qquad RUV=(-1)^{|E\cap A|}.
\]

The observer receives \(A,R,U,V\) and the previous observations. In
replaying a recording, the outputs may depend on previous trials and
\(A\). The current \(R\) is available to the recording only through
\(C=RB\), where \(B\) is a fresh independent sign with mean
\(\eta\in[0,1]\). The value \(\eta=0\) describes a completely hidden
sign. The observer has no access to the current internal states or the
realized hint \(C\).

\subsection{2. Reduction to moments and exact
power}\label{reduction-to-moments-and-exact-power}

For a law \(\lambda\) on admissible \(E\), define \[
 g_A(\lambda)=\mathbb E_\lambda(-1)^{|E\cap A|},\qquad
 \beta(n,d,s)=\min_\lambda\max_{1\le |A|\le d}|g_A(\lambda)|.
\] Symmetrizing \(\lambda\) over permutations of the \(n\) coordinates
preserves the bound \(|E|\le s\) and does not increase the maximum. Thus
the minimum can be taken over laws of \(M=|E|\) on \(\{0,\dots,s\}\),
with a uniform choice of mask of the given weight. For such a law,
\(g_A=\mathbb E q_{|A|}(M)\), where \[
 q_r(m)=\frac{\displaystyle\sum_{j=0}^r(-1)^j
                     \binom mj\binom{n-m}{r-j}}{\binom nr}.
\] These are normalized binary Krawtchouk polynomials. The optimum is
computed by a linear program with \(s+1\) probabilities and \(2d\)
constraints on the means of \(q_r\).

At \(\eta=0\), the condition \(\beta=0\) is equivalent to matching the
first \(d\) moments of \(M\) and \(W\sim\operatorname{Bin}(n,1/2)\).
Indeed, uniformity of all projections of the vector \(\mathbf 1_E\) onto
at most \(d\) coordinates is equivalent to vanishing of all
corresponding nontrivial sign products. Under a symmetric law, the
probability that \(r\) specified coordinates belong to \(E\) is
\(\mathbb E (M)_r/(n)_r\), where \((x)_r=x(x-1)\cdots(x-r+1)\). These
probabilities equal \(2^{-r}\) for \(1\le r\le d\) if and only if the
first \(d\) moments match.

\textbf{Theorem 1.} If \(\beta\le\eta\), there exist a live mechanism
and a recording with identical laws of the full protocol under every
adaptive choice of the observer. If \(\beta>\eta\), the optimal
guaranteed power over \(T\) pairs at false-alarm level \(\alpha\) is
exactly the power of the test \[
 \operatorname{Bin}\left(T,\frac{1+\eta}{2}\right)
 \quad\text{versus}\quad
 \operatorname{Bin}\left(T,\frac{1+\beta}{2}\right).
\]

\textbf{Proof.} Minimax duality gives coefficients \(w_A\) with
\(\sum_A|w_A|\le1\) and \(\sum_A w_A g_A(\lambda)\ge\beta\) for every
\(\lambda\). This follows from the identity
\(\max_{\|w\|_1\le1}w\cdot g=\|g\|_\infty\) and compact convexity of
both sets. In each trial we choose \(A\) with weight \(|w_A|\), an
independent fair \(R\), and count the sign
\(\operatorname{sgn}(w_A)RUV\). Any remaining probability can be filled
with an independent fair test sign. Under the live mechanism its
conditional mean given the past is at least \(\beta\). Under the
recording the mean is at most \(\eta\), since for fair \(R\) the
conditional mean of \(R\) given \(C\) is \(\eta C\). Coupling the
sequence with independent uniform random variables gives stochastic
bounds for the number of positive signs. The upper binomial tail with
boundary randomization guarantees the stated power.

For the reverse bound, take a single minimizing law \(\lambda_*\) with
fresh randomness in each pair. When \(\beta>\eta\), for each \(A\)
generate an independent sign \(H_A\) with mean \(g_A(\lambda_*)/\beta\).
The canonical sign \(Z\) has mean \(\eta\) under the recording and
\(\beta\) under the live mechanism. With independent fair \(U\) set
\(V=URZH_A\). This produces the live law under the second canonical
distribution. Under the first distribution it is an admissible recording
law, realized as \(UV=CH_A\). The randomized transformation of the
canonical sign is the same in both cases. Using it, \(T\) independent
signs reproduce any adaptive protocol step by step. Thus its power is
bounded by the power of the optimal test on these signs. The likelihood
ratio is monotone in the number of positive signs.

When \(0<\eta\) and \(\beta\le\eta\), the recording uses \(UV=CH_A\)
with the mean of \(H_A\) equal to \(g_A(\lambda_*)/\eta\). The
conditional laws then agree for every action. When \(\beta=\eta=0\), two
independent fair outputs suffice. Agreement of all conditional
transitions implies agreement of full histories.

\subsection{3. A one-sided bound for symmetric
moments}\label{a-one-sided-bound-for-symmetric-moments}

Write \(s_d(n)\) for the smallest \(s\) at which \(\beta(n,d,s)=0\).

\textbf{Lemma.} Let \(\Gamma\subset\mathbb R\) be a finite symmetric
grid, \(Y_0\) a symmetric random variable on \(\Gamma\), \(L\ge0\),
\(L\in\Gamma\). For every integer \(m\ge0\) the following conditions are
equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The moments of \(Y_0\) through order \(2m+1\) can be reproduced on
  \(\Gamma\cap(-\infty,L]\).
\item
  The same moments can be reproduced by a symmetric law on
  \(\Gamma\cap[-L,L]\).
\end{enumerate}

\textbf{Proof.} Sufficiency of the second condition is immediate. For
necessity, set \(Z_0=Y_0^2\) and \(u=L^2\). A symmetric representation
exists if and only if \(m\) moments of \(Z_0\) can be reproduced on the
squares of the points of \(\Gamma\cap[-L,L]\). For \(m=0\) it suffices
to put mass on \(\pm L\). If \(\Gamma\) extends beyond this interval,
let \(-L-h\) with \(h>0\) be the nearest grid point strictly to the left
of \(-L\). If there is no such point, all states already lie in the
interval.

Suppose no representation on squares up to \(u\) exists. We show that
there is a polynomial \(p(z)=(u-z)G(z)\) of degree at most \(m\) for
which \(G\) is nonnegative on the squares of all points of \(\Gamma\),
while \(\mathbb E p(Z_0)<0\). If there are \(r\le m\) available squares,
take \(G(z)\) to be the product of \(z-v\) over available squares
\(v<u\). Then \(p\) vanishes on all available squares and is negative
above \(u\). The variable \(Z_0\) has mass above \(u\); otherwise it
would itself give a representation.

If at least \(m+1\) squares are available, the convex hull of their
vectors \((z,\dots,z^m)\) has dimension \(m\). A violated facet defines
a polynomial \(p\) of degree \(m\), nonnegative on available squares and
with negative expectation. It has \(m\) distinct roots among available
squares because the facet contains at least \(m\) affinely independent
vertices. To the right of \(u\) the sign is constant and must be
negative for the expectation to be negative. Thus \(u\) is one of the
roots, and \(G(z)=p(z)/(u-z)\) is nonnegative on all grid squares. At
\(u\) this follows from the root being simple and the positive sign of
\(G\) to its right.

Now consider the polynomial \[
 P(y)=(L-y)(L+y)(L+y+h)G(y^2).
\] It is nonnegative on all of \(\Gamma\cap(-\infty,L]\): the factors
\(L+y\) and \(L+y+h\) have no grid point between their roots. Its degree
is at most \(2m+1\). Under the symmetric law of \(Y_0\) the odd term
vanishes, so \[
 \mathbb E P(Y_0)=(L+h)\,\mathbb E p(Z_0)<0.
\] Any law with the same moments on the one-sided grid would give a
nonnegative expectation. This contradiction completes the proof.

For the binomial problem, \(Y_0=2W-n\), \(L=2s-n\),
\(\Gamma=\{-n,-n+2,\dots,n\}\). The mean forces \(s\ge n/2\), so
\(L\ge0\) applies. For \(d=2m+1\) it suffices to check \(m\) moments of
the square on the grid of squares up to \(L^2\).

\textbf{Theorem 2.} For \(2\le d\le n\) and even \(d\), \[
 s_d(n)=1+s_{d-1}(n-1).
\] For necessity, weight the law of \(M\) by \(M/(n/2)\) and then
subtract one. The new law lies in \(\{0,\dots,s-1\}\) and has the first
\(d-1\) moments of \(\operatorname{Bin}(n-1,1/2)\) by the identity \[
 \mathbb E[Wf(W)]=\frac n2\,\mathbb E[f(1+W')],\qquad
 W'\sim\operatorname{Bin}(n-1,1/2).
\]

For sufficiency, suppose the law for \(W'\) exists. Then \(s-1\ge d-1\).
Otherwise the polynomial \((x)_s\) of degree \(s\le d-1\) would vanish
on \(\{0,\dots,s-1\}\) while having positive expectation under \(W'\).
The moment polytope on \(\{0,\dots,s\}\) has dimension \(d\). If the
moment vector of \(W\) is outside the polytope, a violated facet gives a
polynomial \(Q\) of degree \(d\) with \(d\) distinct roots in
\(\{0,\dots,s\}\). It is nonnegative on this grid and has negative
binomial expectation. The sign to the right of \(s\) forces a negative
leading coefficient. For even \(d\) the sign is also negative to the
left of all roots, so \(0\) is a root. Hence \(Q(1+x)/(1+x)\) is a
polynomial of degree \(d-1\), nonnegative on \(\{0,\dots,s-1\}\).
Binomial weighting gives it negative expectation under \(W'\),
contradicting the existence of a representation. This proves
sufficiency.

\subsection{4. Thresholds through order
six}\label{thresholds-through-order-six}

\Needspace{10\baselineskip}
\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Maximum order \(d\) & Minimum radius \(s_d(n)\) for exact imitation \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \(\lceil n/2\rceil\) \\
2 & \(\lceil(n+1)/2\rceil\) \\
3 & \(\lceil(n+\sqrt n)/2\rceil\) \\
4 & \(\lceil(n+1+\sqrt{n-1})/2\rceil\) \\
5 & \(\lceil(n+\sqrt{3n-2+2(n\bmod 2)})/2\rceil\) \\
6 & \(1+s_5(n-1)\) \\
\end{longtable}

Order one follows from the mean. For order three, by the lemma it
suffices to reproduce \(\mathbb E Y_0^2=n\) by a mixture of available
squares. The smallest square is \(z_0=n\bmod2\) and the largest \(L^2\),
so the condition is \(L^2\ge n\). The even rows follow from Theorem 2.

Order five additionally requires \(\mathbb E Y_0^4=n(3n-2)\), obtained
by expanding the fourth power of the sum of \(n\) independent fair
signs. Among laws on squares with mean \(n\), the maximum second moment
is \((L^2+z_0)n-L^2z_0\), with mass at the two extreme squares. This
gives \(L^2\ge3n-2\) for even \(n\) and \(L^2\ge3n\) for odd. If this
bound holds, the two available squares neighboring the mean \(n\) give
the minimum second moment. It does not exceed the target, since it is
minimal even on the full set of squares, where the binomial law is
feasible. Interpolating between the two laws with the same mean gives
the required second moment.

For \(n=100\) the six thresholds are \(50,51,55,56,59,60\). For \(n=9\),
order five requires \(s_5(9)=8\), although the continuous bound
\(L^2\ge3n-2\) allows \(L=5\), i.e.~\(s=7\). The radius \(s=8\) is
realized by a symmetric law of \(Y=2M-9\) with \(Y^2=1,9,49\) having
probabilities \(3/8,11/20,3/40\).

\subsection{5. An exact weak signal on an infinite
family}\label{an-exact-weak-signal-on-an-infinite-family}

Let \(L\ge5\) be odd and not divisible by three. Take \[
 n=\frac{L^2+2}{3},\qquad d=5,\qquad s=\frac{n+L}{2}.
\] These give \(n=9,17,41,57,97,121,\dots\). In each case
\(s=s_5(n)-1\), and \(L^2=3n-2\). Set \[
 D_L=L^5+L^4+4L^3-14L^2-5L-41.
\] The exact minimax bias is \[
 \boxed{\displaystyle
 \beta(n,5,s)=\frac{162}{(L^2+2)D_L}\sim 2\sqrt3\, n^{-7/2}.}
\]

\textbf{Lower certificate.} Write \(y=2M-n\) and set \[
 P(y)=(L-y)(y+L)(y+L+2)(y^2-1).
\] It is nonnegative for admissible odd \(y\le L\). To verify the
expansion, write \(G_0=1,\ G_1=-y\) and use \[
 G_{r+1}=-y G_r-r(n-r+1)G_{r-1},
 \qquad G_r=(n)_r q_r(M).
\] This identity follows by multiplying the sum of sign products over
ordered \(r\)-tuples by the sum of all signs. A repeated index
contributes the second term. After dividing \(P\) by the positive number
\((L-1)(L+1)(L+2)(L^2+2)/243\), the coefficients of \(q_0,\dots,q_5\)
are:

\Needspace{10\baselineskip}
\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
\(r\) & Coefficient \(c_r\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & \(-162/(L^2+2)\) \\
1 & \(54(L-2)\) \\
2 & \(-27(L^2-5)\) \\
3 & \(3(L-2)(7L^2-43)\) \\
4 & \(-3(L-2)(L+2)(L^2-7)\) \\
5 & \((L-2)(L^2-10)(L^2-7)\) \\
\end{longtable}

The sum \(\sum_{r=1}^5|c_r|\) equals \(D_L\). Nonnegativity of the
expectation gives \(\max_r|\mathbb E q_r|\ge -c_0/D_L\). The dual test
chooses order \(r\) with probability \(|c_r|/D_L\), chooses \(A\) of
that order uniformly, and multiplies the test sign by
\(\operatorname{sgn}(c_r)\).

\textbf{Upper certificate.} The following admissible law on the roots of
\(P\) attains this bound. The table gives weights multiplied by \(D_L\).

\Needspace{9\baselineskip}
\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
\(y\) & \(D_L\,\Pr(Y=y)\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(-L-2\) & \((L-2)(L-1)^2(L^2+5)/(6(L+3))\) \\
\(-L\) & \((L-2)(L-1)(L^2+5)(L^2+3L+8)/(6L)\) \\
\(-1\) & \((L-2)(L-1)(L+2)(L^2+3L+8)/3\) \\
\(1\) & \((L-2)(L+2)(L^2+5)(L^2+3L+8)/(3(L+3))\) \\
\(L\) & \((L^2+5)(L^2-2L-2)(L^2+3L+8)/(6L)\) \\
\end{longtable}

All weights are positive for \(L\ge5\), and \(-L-2\ge-n\). Substitution
into the recurrence for \(G_r\) gives \(\mathbb E q_0=1\) and
\(\mathbb E q_r=(-1)^{r+1}162/((L^2+2)D_L)\) for \(1\le r\le5\). The
last equality also follows from the first four and \(P=0\) on the
support. Thus the lower and upper bounds coincide.

At \(n=9,s=7\) the bias is \(1/639\). The optimal hidden-sign test
compares parameters \(1/2\) and \(320/639\). At a 5\% false-alarm level,
numerical computation of binomial tails yields a minimum of 4,418,917
pairs (see the verification code) for 95\% power. For 4,418,916 and
4,418,917 pairs the optimal powers are respectively \(0.94999995485315\)
and \(0.95000000729824\). Both values are obtained from binomial tails
with boundary randomization. At \(n=17,s=12\) the bias is \(1/6239\),
and at \(n=41,s=26\) it is \(1/136079\). Even a small hint about the
sign restores exact indistinguishability when \(\eta\ge\beta\).

At \(\eta=0\), Theorem 1 reduces the choice of pair count to two
Bernoulli laws with parameter difference \(\beta/2\). Hoeffding's
inequality and a relative-entropy lower bound give order
\(\beta^{-2}\log(1/\delta)\) when both errors are at most
\(\delta\le1/4\). Thus for fixed errors below \(1/4\) the number of
pairs grows on the order of \(n^7\). At \(s+1\) on the same family the
laws already agree exactly.

\subsection{6. Exact threshold for arbitrary
order}\label{exact-threshold-for-arbitrary-order}

Set \(e=0\) for odd \(d\) and \(e=1\) for even \(d\), \(m=(d-e-1)/2\),
\(N=n-e\). Let \(W'\sim\operatorname{Bin}(N,1/2)\). Consider collections
of \(m\) disjoint adjacent pairs \(\{a_i,a_i+1\}\) in \(\{0,\dots,N\}\).
For each such collection set \[
 G_{\mathbf a}(w)=\prod_{i=1}^{m}(w-a_i)(w-a_i-1).
\] For \(m=0\) take \(G_{\mathbf a}=1\).

\textbf{Theorem 3.} For all \(1\le d\le n\), \[
 \boxed{\quad
 s_d(n)=\lceil\tau_d(n)\rceil,\qquad
 \tau_d(n)=e+\max_{\mathbf a}
       \frac{\mathbb E[W'G_{\mathbf a}(W')]}{\mathbb E[G_{\mathbf a}(W')]} .
 \quad}
\] All denominators are positive. The formula can be evaluated in
rational arithmetic. For fixed \(d\), the number of collections is
\(\binom{N-m+1}{m}\). For example, at \(n=100\) the formula gives
\(s_7=62\), \(s_8=63\).

\textbf{Proof.} It suffices to consider odd \(d\), since Theorem 2
reduces even to odd order. For odd \(d\) we have \(e=0\), \(N=n\). Each
\(G_{\mathbf a}\) is nonnegative on integer weights and has only \(d-1\)
roots, so its binomial expectation is positive. If the moments are
reproduced on \(\{0,\dots,s\}\), then \((s-w)G_{\mathbf a}(w)\) has
nonnegative expectation. Hence \(s\ge\tau_d(n)\) for every admissible
\(s\).

Conversely, suppose \(s\ge\tau_d(n)\). Choosing pairs with roots
\(0,\dots,d-2\) gives
\(\mathbb E[(W'-(d-1))G_{\mathbf a}(W')]=\mathbb E(W')_d>0\). Thus
\(s\ge d\), and the moment polytope on \(\{0,\dots,s\}\) has dimension
\(d\). Its facets are defined by polynomials of degree \(d\),
nonnegative on the grid and having \(d\) simple roots there. Indeed, a
facet contains at least \(d\) affinely independent points of the moment
curve, and \(d+1\) such points are affinely independent by the
Vandermonde determinant. This is a special case of the finite-grid
criterion of Infusino et al.

A facet polynomial with positive leading coefficient is nonnegative to
the right of \(s\) as well, so its binomial expectation is nonnegative.
For a polynomial with negative leading coefficient, the largest root
must equal \(s\). There can be no grid points between any two remaining
roots bounding a negative interval. These roots form adjacent pairs.
Consequently, up to a positive factor the polynomial equals
\((s-w)G_{\mathbf a}(w)\). Under the condition \(s\ge\tau_d(n)\) its
expectation is also nonnegative. Thus the binomial moment vector
satisfies all facet inequalities.

\subsection{7. Bias and the cost of distinguishability near the
threshold}\label{bias-and-the-cost-of-distinguishability-near-the-threshold}

Let \(d\) be fixed, \(n\to\infty\), \(p=d-e=2m+1\), \(k=m+1\). Denote by
\(\rho_k\) the largest root of the probabilists' Hermite polynomial
\(\mathrm{He}_k\), where
\(\mathrm{He}_0=1,\ \mathrm{He}_1=x,\ \mathrm{He}_{k+1}=x\mathrm{He}_k-k\mathrm{He}_{k-1}\).

\textbf{Theorem 4.} In the notation of Theorem 3, \[
 \tau_d(n)=\frac{n+e+\rho_k\sqrt n}{2}+O_d(n^{-1/2}).
\] For \(s=s_d(n)-1\) set \(h_n=\tau_d(n)-s\), so that \(0<h_n\le1\).
Then \[
 \boxed{\quad
 \beta(n,d,s)\asymp_d h_n\,n^{-(p+1)/2}.
 \quad}
\] For odd \(d=2k-1\) the exact asymptotic relation holds: \[
 \beta(n,d,s)\sim 2k!\,h_n\,n^{-k}.
\] The signs \(\asymp_d\) denote two-sided bounds with positive
constants depending only on \(d\). The bounds also hold along sequences
with \(h_n\to0\).

\textbf{Normalization and location of the threshold.} Let \(\mu_n\) be
the law of \(X=(2W-n)/\sqrt n\) for \(W\sim\operatorname{Bin}(n,1/2)\),
and let \(\nu_{n,e}\) be the law with density \((1+x/\sqrt n)^e\)
relative to \(\mu_n\). At \(e=1\) it is the law of
\((2(1+W')-n)/\sqrt n\), where \(W'\sim\operatorname{Bin}(n-1,1/2)\).
Set \(b_*=(2\tau_d(n)-n)/\sqrt n\). By Theorem 3 this is the maximum of
\(\nu_{n,e}[xG]/\nu_{n,e}[G]\), where after rescaling \[
 G(x)=\prod_{i=1}^{m}\big((x-c_i)^2-n^{-1}\big)
\] and \(c_i\) are the midpoints of adjacent pairs in the grid for
\(\nu_{n,e}\). The notation \(\nu[f]\) denotes expectation of \(f\)
under measure \(\nu\).

Compare this maximum with \[
 \lambda_{n,e}=\max_{\deg f\le m,\ f\ne0}
               \frac{\nu_{n,e}[x f^2]}{\nu_{n,e}[f^2]} .
\] For a uniform comparison over all pairs divide \(G\) and
\(\prod_i(x-c_i)^2\) by \(\prod_i(1+c_i^2)\). Their coefficients differ
by \(O_d(n^{-1})\) because each normalized factor has bounded
coefficients. The normalized polynomials
\(f=\prod_i(x-c_i)/\sqrt{1+c_i^2}\) form a compact family upon adding
limits \(c_i=\pm\infty\), in which the corresponding factor becomes the
constant \(\mp1\). None of the limiting polynomials is zero.
Consequently \(\mathbb E_{\gamma} f^2\) is uniformly bounded away from
zero, where \(\gamma\) is the standard normal law. The moments of
\(\nu_{n,e}\) of any fixed order converge to those of \(\gamma\), so the
denominators of the normalized ratios are also bounded away from zero.
It follows that \(b_*\le\lambda_{n,e}+O_d(n^{-1})\).

The number \(\lambda_{n,e}\) is the largest eigenvalue of multiplication
by \(x\) projected onto polynomials of degree at most \(m\) in
\(L^2(\nu_{n,e})\). Its eigenvalues are the roots of the monic
orthogonal polynomial \(P_{k,n,e}\) of degree \(k\). Indeed, for each of
the \(k\) simple real roots \(a\), the polynomial \(P_{k,n,e}(x)/(x-a)\)
is an eigenvector because \(P_{k,n,e}\) is orthogonal to all polynomials
of degree at most \(m\). The moments of the centered normalized sum of
\(N\) independent fair signs differ from the Gaussian moments by
\(O_d(N^{-1})\) at each fixed order. In even orders, the leading
contribution comes from pairwise matching indices, and odd moments
vanish. Thus the coefficients of the monic orthogonal polynomials of
this sum differ from the Hermite coefficients by \(O_d(N^{-1})\).
Simplicity of the roots transfers the same bound to the roots.
Accounting for the shift and scale for \(\nu_{n,e}\) yields \[
 \lambda_{n,e}=\frac{e+\sqrt{n-e}\,(\rho_k+O_d(n^{-1}))}{\sqrt n}.
\]

The roots of the monic maximizer \(P_{k,n,e}(x)/(x-\lambda_{n,e})\)
converge to the remaining roots of \(\mathrm{He}_k\). They are bounded
and pairwise separated. Replace each root with the nearest pair
midpoint. For sufficiently large \(n\) the pairs belong to the grid and
are disjoint. The coefficients of the resulting monic \(f\) change by
\(O_d(n^{-1/2})\). The Rayleigh quotient changes by \(O_d(n^{-1})\)
because the linear term in its variation vanishes at the eigenvector.
Replacing \(f^2\) by \(G\) contributes another \(O_d(n^{-1})\).
Consequently \(b_*=\lambda_{n,e}+O_d(n^{-1})\), which gives the estimate
for \(\tau_d(n)\).

\textbf{Moment deficit at the last distinguishable step.} Set
\(b=(2s-n)/\sqrt n\) and \(\varepsilon=b_*-b=2h_n/\sqrt n\). On the
truncated grid denote by \(\Delta\) the maximum of \(\nu_{n,e}[(x-b)G]\)
over monic products \(G\) whose pairs define facets with negative
leading coefficient. Such facets have the form \[
 Q(x)=(b-x)(1+x/\sqrt n)^e G(x).
\] At \(e=1\) the factor \(1+x/\sqrt n\) supplies the mandatory left
root. This follows from the sign changes at simple roots and the even
degree \(d\). For odd \(d\) no left root occurs in such a facet.

For any family of pairs whose ratio \(\nu_{n,e}[xG]/\nu_{n,e}[G]\) tends
to \(\rho_k\), the pair midpoints converge, after ordering, to the
remaining roots of \(\mathrm{He}_k\). Indeed, each limiting normalized
square in the compact family above must attain the maximum Rayleigh
quotient for \(\gamma\). The largest Gaussian eigenspace is
one-dimensional and generated by a polynomial of full degree \(m\), so
no root escapes to infinity, and the limiting roots must coincide with
those of this polynomial. In particular, the global maximizer for
\(b_*\) at large \(n\) defines an admissible facet on the truncated
grid, since the remaining roots are strictly less than \(\rho_k\). Any
violated facet satisfies the same conclusion about limiting roots
because its ratio belongs to \((b,b_*]\).

On violated facets \(\nu_{n,e}[G]\) converges uniformly to \[
 K_k=\mathbb E_{\gamma}
   \left[\left(\frac{\mathrm{He}_k(X)}{X-\rho_k}\right)^2\right]=k!.
\] The last equality follows from the Christoffel--Darboux formula for
the kernel \(\sum_{j=0}^{k-1}\mathrm{He}_j(x)\mathrm{He}_j(\rho_k)/j!\)
and the identity \(\mathrm{He}'_k=k\mathrm{He}_{k-1}\). Indeed, the
kernel equals
\(\mathrm{He}_{k-1}(\rho_k)\mathrm{He}_k(x)/((k-1)!(x-\rho_k))\), and
its squared norm equals its value at \(x=\rho_k\). The violation of any
facet is the product of \(\nu_{n,e}[G]\) and the distance from \(b\) to
its ratio. For the global maximizer this distance equals
\(\varepsilon\); for all others it is no greater than \(\varepsilon\).
Thus \[
 \Delta=(k!+o(1))\varepsilon.
\]

\textbf{Lower bound on bias.} Denote by
\(\widetilde q_r(x)=q_r((n+x\sqrt n)/2)\) the Krawtchouk polynomials in
the scale \(x\). The recurrence of Section 5 shows that the coefficients
of \(n^{r/2}\widetilde q_r\) are uniformly bounded for fixed \(r\), and
their leading coefficients converge to \((-1)^r\). Thus the change of
basis from monomials to \(n^{r/2}\widetilde q_r\) has uniformly bounded
coefficients. Let \(Q=\sum_{r=0}^d u_r\widetilde q_r\) be a facet with
deficit \(\Delta\). Since \(\mu_n[\widetilde q_r]=0\) for \(r>0\), we
have \(u_0=-\Delta\). Under any admissible law \(Q\) is nonnegative,
giving \[
 \beta\ge\Delta\big/\sum_{r=1}^d |u_r|.
\] In the odd case \(Q\) has leading coefficient \(-1\), and the
remaining coefficients are bounded because the roots of the
corresponding \(G\) are bounded. Hence
\(\sum_{r=1}^d|u_r|=(1+o(1))n^{d/2}\). In the even case the leading
coefficient of \(Q\) equals \(-n^{-1/2}\), the remaining coefficients
are bounded, and \(\sum_{r=1}^d|u_r|=O_d(n^{(d-1)/2})\).

\textbf{Upper bound on bias.} In the odd case decrease the \(d\)-th
moment of \(\mu_n\) by \(\Delta\), leaving the other moments through
order \(d\) unchanged. Each facet with negative leading coefficient
receives an increment \(\Delta\). Facets with positive leading
coefficient have the form \((x+\sqrt n)G_+(x)\), where \(G_+\) is a
product of adjacent-pair factors. Divide by \(\sqrt n\prod_i(1+c_i^2)\).
The expectation of the normalized polynomial is uniformly bounded away
from zero by the same compactness argument, and the change in
expectation tends to zero. Consequently the modified moment vector is
realized on the truncated grid. Its only nonzero nonconstant Krawtchouk
expectation has magnitude \(\Delta n^{d/2}/(n)_d\).

In the even case decrease the \((d-1)\)-th moment by \(2\Delta\),
keeping all other moments through \(d\) unchanged. Facets with positive
leading coefficient have the form \(G_+\) from \(d/2\) adjacent pairs.
After normalization their original expectations are bounded away from
zero, and the shift tends to zero. Consider any sequence of facets with
negative leading coefficient that could be violated after the shift. The
coefficients of the normalized polynomials \(Q/\prod_i(1+c_i^2)\) are
uniformly bounded. The shift of such a normalized expectation is
\(O_d(\Delta)\). Hence the original expectations of potentially violated
facets are bounded above by \(O_d(\Delta)\). These expectations equal
\((b-\nu_{n,e}[xG]/\nu_{n,e}[G])\nu_{n,e}[G]/\prod_i(1+c_i^2)\). The
last factor is bounded away from zero. Thus their ratios tend to
\(\rho_k\), and their midpoints \(c_i\) are bounded. The coefficient of
\(x^{d-1}\) in the polynomial \(Q\), with \(G\) monic, then equals
\(-1+O_d(n^{-1/2})\), as seen from \((b-x)(1+x/\sqrt n)G\). Consequently
the shift increases each of these expectations by at least \(\Delta\),
ruling out violation. The modified vector is again realized. The
expectations of \(\widetilde q_r\) with \(r<d-1\) remain zero, and the
other two have absolute value at most \(O_d(\Delta n^{-(d-1)/2})\). This
completes the proof.

\textbf{Corollary.} For a completely hidden sign and fixed positive
bounds on type I and type II errors whose sum is strictly below one
(e.g., 5\% each), the minimum number of pairs at the last
distinguishable step is \[
 T_{\min}\asymp_d \frac{n^{p+1}}{h_n^2}.
\] Here we used the exact binomial reduction of Theorem 1 and the order
\(\beta^{-2}\) for distinguishing two Bernoulli laws at fixed errors.
For \(h_n\asymp1\) we obtain \(n^{p+1}\), and for \(h_n\asymp n^{-1/2}\)
we obtain \(n^{p+2}\). Both regimes occur infinitely often for each
fixed \(d\ge3\). Indeed, fix the parity of \(n\). The fractional part of
the leading term \(\tau_d(n)\) is then determined by \(\rho_k\sqrt n/2\)
plus a constant. This quantity grows without bound, and its increment
along the selected parity is of order \(n^{-1/2}\). For the first regime
one can take \(n\) away from integer values of the leading term. For the
second, after the first crossing of the next integer, add a fixed even
number to \(n\), large enough for the positive overshoot to dominate the
remainder \(O_d(n^{-1/2})\). The overshoot remains of order
\(n^{-1/2}\). For \(d=1,2\), the formula of Theorem 3 gives
\(h_n\in\{1/2,1\}\) and \(T_{\min}\asymp n^2\).

\Needspace{7\baselineskip}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Maximum order \(d\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
For \(h_n\asymp 1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
For \(h_n\asymp n^{-1/2}\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
3, 4 & \(n^4\) & \(n^5\) \\
5, 6 & \(n^6\) & \(n^7\) \\
7, 8 & \(n^8\) & \(n^9\) \\
\end{longtable}

On the family of Section 5, \(\beta\sim 2\sqrt3\,n^{-7/2}\), and by
Theorem 4, \(h_n\sim 1/(2\sqrt{3n})\). The source of the additional
power is directly visible in the polynomial \(P\) of that section. At
\(Y=2W-n\) its binomial expectation equals \(-2(L+2)(n-1)\), since the
odd part vanishes and \(L^2=3n-2\). After normalization
\(P(\sqrt n\,x)/n^{5/2}\) the expectation is of order \(n^{-1}\). In the
basis \(\widetilde q_r\) the leading coefficient is of order
\(n^{5/2}\), so the bias is of order \(n^{-1}n^{-5/2}\). The matching
upper certificate of Section 5 gives the exact value. In order three an
example of the same regime is given by \(n=L^2+2\), \(s=(n+L)/2\), where
\(L\ge1\) is an integer. For the rational threshold of Theorem 3 we have
\[
 h_n=\frac{L+2}{2(L^2+L+1)}\asymp n^{-1/2}.
\] Indeed, in scale \(y=2w-n\) an adjacent pair has midpoint \(c\) of
parity opposite to \(n\), and the ratio for \(y\) equals
\(-2cn/(n+c^2-1)\). On the negative half-axis the maximum is attained at
\(c=-(L+1)\): the function \(2un/(n+u^2-1)\) increases up to
\(u=\sqrt{n-1}\) and then decreases; comparison of the two nearest
admissible values \(L-1,L+1\) gives the second. Therefore
\(2\tau_3(n)-n=L+(L+2)/(L^2+L+1)\), which yields the stated formula. The
continuous square-root estimate gives the same order but not the exact
rational distance. Moving up one order while simultaneously increasing
\(n,s\) by one preserves \(h_n\) for both pairs of orders \(3,4\) and
\(5,6\).

\subsection{8. A block of independent interventions with a shared
mask}\label{a-block-of-independent-interventions-with-a-shared-mask}

Modify the protocol. In each block the law of the mask \(E\) is fixed
before the observer chooses actions. All trials in the block use one
realization of \(E\). The observer simultaneously chooses up to \(j\)
sets \(A_i\) of size at most \(d\) and uses independent fair hidden
signs \(R_i\). The first readings have independent fresh fair
multipliers, so \(U_i\) are independently uniform conditional on
\(E,A_i,R_i\). The recording may coordinate its outputs within the
block. The entire vector \((R_i)\) is hidden from it until all outputs
have been issued. Write \(Z_i=R_iU_iV_i\). Under the recording, vector
\((Z_i)\) is conditionally uniform given any past and any chosen
\(A_i\), since it is obtained from the hidden sign vector by
multiplication with output products independent of it.

First suppose the admissible sets \(A_i\) in each block have linearly
independent indicator vectors over \(\mathbb F_2\). In particular,
pairwise disjoint nonempty sets are admissible.

\textbf{Theorem 5.} For such blocks of length at most \(j\), the
threshold of exact indistinguishability is \(s_{\min(jd,n)}(n)\).

Indeed, for the live mechanism the joint moments of a block are \[
 \prod_{i\in I} Z_i=(-1)^{|E\cap\bigtriangleup_{i\in I} A_i|}.
\] If \(s\ge s_{\min(jd,n)}(n)\), a mask can be chosen independently in
every block with all nontrivial moments through order \(\min(jd,n)\)
equal to zero. Linear independence ensures that each nonempty symmetric
difference is nonempty. As the size of such a difference is at most
\(\min(jd,n)\), all nontrivial joint moments vanish. Thus the vector is
uniform. The recording reproduces the full conditional laws with fresh
independent fair outputs. This works even under adaptation between
blocks.

Conversely, any nonempty \(A\) of size at most \(\min(jd,n)\) can be
partitioned into disjoint nonempty \(A_i\) of size at most \(d\). The
product of observed \(Z_i\) yields the parity on \(A\) under the live
mechanism and a fair sign under the recording. Apply the test of Theorem
1 with maximum order \(\min(jd,n)\). If \(s<s_{\min(jd,n)}(n)\), then
\(\beta>0\), and this test distinguishes the mechanisms in finitely many
blocks.

For \(n=9,d=5,s=8\) a single trial allows exact imitation. Two trials on
a shared mask with a variable partition of the chosen set into parts of
size at most five reveal all orders through nine, and \(s_9(9)=9\). For
this \(s\) order nine is indeed necessary: a uniform even-weight mask on
nine coordinates does not exceed weight eight and has uniform
projections on any eight coordinates.

\textbf{Repeating one reading.} If identical \(A_1=A_2=A\) are permitted
in a block with a shared mask and independent hidden signs, the live
mechanism always gives \(Z_1=Z_2\), whereas the recording does so with
conditional probability \(1/2\). For fixed nonempty \(A\) and \(s\ge1\)
the optimal guaranteed power over \(T\) blocks at level \(\alpha\)
equals \(\min(1,\alpha 2^T)\). Achievability follows from the event of
agreement in all blocks with possible randomization. For the upper bound
compare a recording with independent fair outputs to a live mechanism
choosing independently across blocks between the empty mask and a mask
consisting of one coordinate in \(A\), with equal probabilities. The
live block law then equals the recording law conditional on agreement.
At \(s=0\) both live signs are always \(+1\), and an analogous argument
gives power \(\min(1,\alpha 4^T)\). In all cases five blocks suffice for
100\% power at level at most \(2^{-5}=3.125\%\) without randomization.

\textbf{Full mask readout.} At \(j=n\) all \(n\) singleton sets can be
read simultaneously. Under the live mechanism the reconstructed mask
always lies in the ball \(S=\{E:|E|\le s\}\). Under the recording the
reconstructed mask is conditionally uniform on the full cube, so the
probability of \(S\) equals \[
 p_s=2^{-n}\sum_{\ell=0}^s\binom n\ell.
\] For this fixed experiment the exact optimal guaranteed power at level
\(\alpha\) over \(T\) blocks is \[
 \min\{1,\alpha p_s^{-T}\}.
\] The test checks whether all reconstructed masks fall in \(S\),
randomizing on this event if needed. For the upper bound take a live
mechanism independently choosing a mask uniformly in \(S\) and a
recording with independent fair outputs. For this pair the live protocol
law equals the recording law conditional on all masks falling in \(S\),
including the fresh \(R_i,U_i\). The Neyman--Pearson lemma gives the
stated power. For \(n=9,s=8\) we have \(p_s=511/512\). At level 5\% the
minimum block count for 95\% power is 1,507, or 13,563 singleton paired
readings with a shared mask within each block.

In the block protocol, the ability to preserve the same realization of
\(E\) between readings is a separate experimental condition. The
original protocol allows a fresh mask in each trial. For it, agreement
of full adaptive histories is still governed by Theorem 1.

\subsection{9. Robustness of repeated readings to mask
changes}\label{robustness-of-repeated-readings-to-mask-changes}

Consider a block of two readings of one nonempty set \(A\). Masks
\(E_1,E_2\) may differ, \(|E_i|\le s\). As in Section 8, signs
\(R_1,R_2\) are independent, fair, and completely hidden from the
recording until both outputs are issued. Denote by \(H\) the history
before the block. If \(A\) is chosen randomly, the conditional law of
the mask pair is specified before the fresh choice of \(A\) and is
independent of the observer's private randomization. Require \[
 \Pr(E_1\ne E_2\mid H)\le\varepsilon
\] in each block. This is a conditional bound. The law of the mask pair
may depend on history. Let \(D=E_1\mathbin{\triangle}E_2\) and
\(Y=\mathbf 1\{Z_1=Z_2\}\). Under the live mechanism, \[
 2Y-1=(-1)^{|D\cap A|}.
\] Under the recording \(Y\) is conditionally fair given any \(H,A\),
even if the recording coordinates its outputs within the block.

\subsubsection{9.1. A fixed coordinate
set}\label{a-fixed-coordinate-set}

\textbf{Theorem 6.} Let \(s\ge1\). For fixed \(A\) and
\(0\le\varepsilon<1/2\), the optimal guaranteed power over \(T\) blocks
equals exactly the power of a level-\(\alpha\) test for \[
 \operatorname{Bin}(T,1/2)
 \quad\text{versus}\quad
 \operatorname{Bin}(T,1-\varepsilon).
\] At \(\varepsilon\ge1/2\) exact indistinguishability of full protocols
is possible.

\textbf{Proof.} A parity change is possible only when \(E_1\ne E_2\), so
under the live mechanism \(\Pr(Y=1\mid H)\ge1-\varepsilon\). Coupling
via fresh independent uniform random variables gives stochastic
dominance of the agreement count over the indicated binomial law. The
upper binomial tail with boundary randomization guarantees the
corresponding power.

For the reverse bound fix \(i\in A\) and use masks
\(\varnothing,\{i\}\). The first mask is uniform on these two values and
the second switches to the other value with probability \(\varepsilon\),
independently of the first. This defines independent blocks in which
\(Y\) has parameter \(1-\varepsilon\), while \(Z_1\) is uniform and
independent of \(Y\). A recording with independent fair outputs has the
same conditional distribution of the remaining observations given \(Y\).
In particular, \(R_1,R_2,U_1,U_2,Z_1\) are independent fair signs under
both laws and independent of \(Y\). The remainder of the protocol is
reconstructed from them and \(Y\). The Neyman--Pearson lemma gives the
exact upper bound. At \(\varepsilon\ge1/2\) the recording is imitated by
the same construction with mask-change probability \(1/2\). At \(s=0\)
the masks are deterministic and both live parities always equal \(+1\).

\textbf{Independent regeneration.} Now suppose the first value is
sampled from the conditional law \(\lambda_H\). With conditional
probability \(\varepsilon\) the second is drawn independently from the
same law; otherwise the first value is preserved. The moment
\(g_A=\mathbb E_{\lambda_H}(-1)^{|E\cap A|}\) gives \[
 \Pr(Y=1\mid H)=1-\frac{\varepsilon}{2}+\frac{\varepsilon}{2}g_A^2.
\] For fixed \(A\) and \(s\ge1\) the exact binomial alternative
parameter is \(1-\varepsilon/2\). Equality and exactness follow from the
uniform law on \(\varnothing,\{i\}\) at \(i\in A\), as in the proof of
Theorem 6. Indistinguishability is possible at \(\varepsilon=1\). In
this model \(\varepsilon\) denotes the probability of triggering
regeneration. The regenerated mask may coincide with the old one.

\subsubsection{9.2. Random choice of the repeated
set}\label{random-choice-of-the-repeated-set}

For \(n\ge3,\ s=n-1,\ 1\le d\le n-2\) we obtain an exact reduction by
allowing the repeated set \(A\) to be chosen afresh in each block.
Define \[
 \theta(\varepsilon)=
 \min_{\nu:\,\nu(\varnothing)\ge1-\varepsilon}
  \max_{1\le |A|\le d}
   \big|\mathbb E_\nu(-1)^{|D\cap A|}\big|,
\] where \(\nu\) is the law of \(D\) on the full Boolean cube.

\textbf{Theorem 7.} At \(\theta(\varepsilon)>0\) the optimal guaranteed
power over \(T\) blocks, including adaptive choice of the repeated set
between blocks, equals exactly the power of the binomial test with
parameters \(1/2\) and \((1+\theta(\varepsilon))/2\). At
\(\theta(\varepsilon)=0\) exact imitation of full protocols is possible.
Consequently the critical mask-change level is \(1-M(n,d)\), where
\(M(n,d)\) is the largest mass of the empty mask among \(d\)-wise
uniform laws on the cube.

\textbf{Proof.} For achievability apply the minimax duality of Theorem 1
to sign \(2Y-1\) and the convex set of laws of \(D\). The observer
chooses a fresh \(A\) according to the weights of the dual solution,
including the sign of the coefficient, while under the recording the
counted sign remains conditionally fair. The power bound follows from
the same coupling as in Theorem 6.

For the reverse bound we show that for any fixed \(D\), \(E_1\) can be
chosen so that neither mask reaches weight \(n\) and \(Z_1\) is
conditionally fair for all admissible \(A\). Identify masks with vectors
over \(\mathbb F_2\) and set \(F=(1,\ldots,1)\). Let \(v=F\) if \(|D|\)
is even. If \(|D|\) is odd, choose a coordinate from \(D\) and zero the
corresponding coordinate of \(F\), obtaining \(v\). In both cases
\(v\cdot D=0\) and \(|v|\ge n-1>d\). Take \(E_1\) uniform on the
hyperplane \(v\cdot E_1=1+v\cdot F\), and \(E_2=E_1+D\). Both masks lie
in this hyperplane, which excludes \(F\). For each \(A\) of weight one
through \(d\) the linear form with indicator \(A\) is independent of
\(v\), so \(Z_1\) is fair conditional on \(D\).

Choose a single minimizing law \(\nu\) with fresh randomness in each
block. The extra observations given \(Y\) have a common conditional law
under the alternative and the recording. For each \(A\) the mean of the
live sign \(2Y-1\) has magnitude no greater than
\(\theta(\varepsilon)\). When \(\theta\) is positive, the corresponding
pair of laws can be obtained from a canonical sign with means zero and
\(\theta\) by multiplication by an independent sign with mean
\(\mathbb E_\nu(-1)^{|D\cap A|}/\theta\), as in Theorem 1. The same
transformation reproduces the adaptive protocol step by step. At
\(\theta=0\) the conditional laws agree directly. Vanishing of
nontrivial parities through order \(d\) is equivalent to \(d\)-wise
uniformity. This gives threshold \(1-M(n,d)\).

\textbf{Exact solution for \(n=9,\ d=5,\ s=8\).} After choosing size
\(r\in\{1,\dots,5\}\) according to the weights \[
 a=(15,54,70,63,35)/237
\] choose \(A\) uniformly among sets of size \(r\). For each
\(w=|D|\ge1\) the conditional mean of the agreement sign is
\(\sum_r a_r q_r(w)\). The exact values are given in the table. \[
\begin{array}{c|rrrrrrrrrr}
w&0&1&2&3&4&5&6&7&8&9\\
2133\sum_r a_r q_r(w)&2133&613&85&-27&-27&-27&-27&5&53&-27
\end{array}
\] Thus the conditional agreement probability under the live mechanism
is at least \(1-40\varepsilon/79\). For the upper certificate set
\(D=\varnothing\) with probability \(1-\varepsilon\). At
\(D\ne\varnothing\) distribute the weight over values \(3,4,5,6,9\) with
probabilities \((30,9,9,30,1)/79\) and choose the mask uniformly at the
given weight. Substitution into formula \(q_r\) gives \[
 \mathbb E[q_r(|D|)\mid D\ne\varnothing]=-1/79\qquad (r=1,\ldots,5).
\] Hence for \(\varepsilon\le79/80\) all observed moments simultaneously
equal \(1-80\varepsilon/79\). At \(\varepsilon\ge79/80\) one can use the
construction for \(\varepsilon=79/80\). In conclusion, \[
 \theta(\varepsilon)=\max\{0,\,1-80\varepsilon/79\}.
\] Thus with random choice of size and coordinate set, the exact
indistinguishability threshold is \(79/80=98.75\%\). The block count
grows as the threshold is approached. It is essential for this
calculation that the mask-change law does not depend on which fresh set
is chosen.

\subsubsection{9.3. Power and block count}\label{power-and-block-count}

At false-alarm level \(5\%\) for the binomial null
\(K_0\sim\operatorname{Bin}(T,1/2)\), choose an integer \(k\) with
\(\Pr(K_0>k)\le0.05\le\Pr(K_0\ge k)\). The test decides in favor of the
live mechanism at \(K>k\) and at \(K=k\) does so with probability \[
 \gamma_T=\frac{0.05-\Pr(K_0>k)}{\Pr(K_0=k)}.
\] For alternative parameter \(u>1/2\) the power equals
\(\Pr_u(K>k)+\gamma_T\Pr_u(K=k)\). Monotonicity of the likelihood ratio
in \(K\) follows from the binomial probability formula. The minimum size
is the first \(T\) at which power is at least \(95\%\). The table is
computed in exact rational arithmetic.

\Needspace{10\baselineskip}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Change or regeneration probability \(\varepsilon\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Power over 5 blocks, fixed \(A\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Minimum blocks, fixed \(A\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Minimum blocks, random \(A\), \(n=9,\ d=5,\ s=8\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Minimum blocks, independent regeneration, fixed \(A\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0\% & 100\% & 5 & 5 & 5 \\
1\% & 95.675\% & 5 & 5 & 5 \\
10\% & 62.986\% & 13 & 9 & 9 \\
30\% & 21.129\% & 64 & 18 & 18 \\
\end{longtable}

Each block contains two paired readings. For example, with 30\%
arbitrary changes, 128 readings are needed for a fixed set or 36 for a
random set in the nine-coordinate example.

For five blocks \(k=4\), \(\gamma_5=3/25\), and the power equals
\(u^4(3+2u)/5\). The equation \(u^4(3+2u)/5=19/20\) specifies the exact
critical parameter \(u_*\in(1/2,1)\). Numerically
\(u_*\simeq0.98840646\). For a fixed set five blocks give 95\% power up
to and including \(\varepsilon=1-u_*\simeq1.159\%\). With random
selection for \((9,5,8)\) the bound is \(79(1-u_*)/40\simeq2.290\%\).
For a fixed set and 1\% arbitrary changes, even the rule ``all five
agree'' gives at least \(0.99^5=95.099\%\) power at \(2^{-5}=3.125\%\)
false alarms.

\textbf{Conditional persistence guarantee.} An unconditional change
frequency alone allows a shared random failure mode for the entire
experiment. For example, for fixed \(A\) with probability
\(2\varepsilon\) choose for all blocks the live law imitating a
recording at conditional change frequency \(1/2\), and in the remaining
experiments preserve the mask perfectly. The unconditional change
probability in each block is then \(\varepsilon\) for
\(\varepsilon\le1/2\), but the power of any level-\(\alpha\) test is
bounded above by \(1-2\varepsilon(1-\alpha)\) for any block count. This
gives at most \(81\%\) at \(\varepsilon=10\%\) and \(43\%\) at
\(\varepsilon=30\%\) at level \(5\%\). The conditional bound must be
ensured by the protocol itself or justified by a failure model.

\subsection{10. Sign leakage under mask
changes}\label{sign-leakage-under-mask-changes}

Retain the protocol of Section 9 with two readings of one set. The fresh
signs \(R_1,R_2\) are independent and fair. The recording sees a joint
hint \(C\) before issuing both outputs. The observer has access to
\(R_1,R_2\) and the outputs, but not to the realized hint \(C\). The
hint channel is fixed and uses fresh randomness in each block.
Conditional on the history, the selected set, and \(C\), the recording
has no other information about the fresh vector \(R=(R_1,R_2)\). The
live mask law is independent of \(R\) and of the channel randomness. As
in Section 9, \(\varepsilon\) bounds the conditional probability of a
mask change.

Let \(H_i=U_iV_i\), \(P=R_1R_2\) and \(S=Z_1Z_2=P H_1H_2\). Under the
live mechanism \(S=(-1)^{|D\cap A|}\). Denote by \(\theta\) the
corresponding minimax bias from Section 9. For fixed nonempty \(A\) at
\(s\ge1\) this is \(\max(0,1-2\varepsilon)\). For varying \(A\) at
\(s=n-1,\ 1\le d\le n-2\) use \(\theta(\varepsilon)\) from Theorem 7.
The constructions of Section 9 provide a live law that realizes the
minimax bias and for which the first reconstructed sign \(Z_1\) is
independent of \(S,R,U_1,U_2\) and fair conditional on \(A\).

\subsubsection{10.1. Independent and correlated noise
signs}\label{independent-and-correlated-noise-signs}

Let \(C_i=R_iB_i\), where the pair \((B_1,B_2)\) is independent of
\(R\), and \(B_1,B_2\) may be dependent on one another. Denote \[
 \kappa=\mathbb E(B_1B_2),\qquad \rho=|\kappa|.
\]

\textbf{Theorem 8.} At \(\theta\le\rho\) the live mechanism and
recording can have identical laws of the full adaptive protocol. At
\(\theta>\rho\) the optimal guaranteed power over \(T\) blocks at level
\(\alpha\) equals exactly the power of the test \[
 \operatorname{Bin}\left(T,\frac{1+\rho}{2}\right)
 \quad\text{versus}\quad
 \operatorname{Bin}\left(T,\frac{1+\theta}{2}\right).
\] In particular, the critical probabilities of mask change are \[
 \varepsilon_{\mathrm{crit}}^{\mathrm{fix}}=\frac{1-\rho}{2},\qquad
 \varepsilon_{\mathrm{crit}}^{(9,5,8)}=\frac{79}{80}(1-\rho).
\] For independent noise signs with means \(\eta_1,\eta_2\) we have
\(\rho=|\eta_1\eta_2|\). For a common mean \(\eta\) this gives
\(\rho=\eta^2\).

\textbf{Achievability.} For uniform \(R\) the hint \(C=(C_1,C_2)\) is
uniform and independent of the pair \(B\), hence \[
 \mathbb E[P\mid C]=\kappa C_1C_2.
\] Thus under any admissible output strategy the mean of sign \(S\)
conditional on the history and \(A\) lies in \([-\rho,\rho]\). By
minimax duality there are weights \(w_A\) with \(\sum_A|w_A|\le1\) such
that \(\sum_A w_A\,\mathbb E_\nu(-1)^{|D\cap A|}\ge\theta\) for any
admissible mask-change law. For fixed \(A\) in regime \(\theta>\rho\),
\(w_A=1\) suffices. Choose \(A\) with probability \(|w_A|\) and count
\(\operatorname{sgn}(w_A)S\), filling any remaining probability with a
fresh fair sign. Under the recording the conditional mean of the counted
sign is at most \(\rho\); under the live mechanism it is at least
\(\theta\). Coupling across blocks yields the stated power of the upper
binomial tail with boundary randomization.

\textbf{Reverse bound.} Choose a minimizing live law, independent across
blocks, with \(g_A=\mathbb E_\nu(-1)^{|D\cap A|}\) and
\(|g_A|\le\theta\). At \(\rho>0\) the recording takes a shared fresh
fair sign \(W\) and forms the output products \[
 H_1=C_1W,\qquad H_2=C_2W\,\operatorname{sgn}(\kappa)\,J_A,
\] where \(J_A\) is an independent sign. Then
\(S=\operatorname{sgn}(\kappa)B_1B_2J_A\), while \(Z_1=B_1W\) is fair
and independent of \(S,R\). Choosing \(U_1,U_2\) as fresh independent
fair signs, the recording sets the remaining outputs as \(V_i=U_iH_i\).
As in the live construction of Section 9, the full block is
reconstructed from \(S\) and the signs \(R_1,R_2,U_1,U_2,Z_1\)
independent of it.

When \(\theta\le\rho\), choose \(\mathbb E J_A=g_A/\rho\). This
reproduces the live block law at each \(A\), with all recorded signs. At
\(\rho=\theta=0\) independent fair outputs suffice. When
\(\theta>\rho\), compare canonical signs with means \(\rho\) and
\(\theta\). In both cases multiply the canonical sign by an independent
\(J_A\) with mean \(g_A/\theta\). In the second case the resulting \(S\)
has the required live law. In the first case the described recording
realizes the transformation because \(\operatorname{sgn}(\kappa)B_1B_2\)
has mean \(\rho\). At \(\rho=0\) the first side is also realized by
independent fair outputs. Using one fresh canonical sign per block, the
same randomized transformation reproduces the full protocol under any
adaptive choice of \(A\) between blocks. The Neyman--Pearson lemma for
the canonical signs gives the upper power bound.

The identity \(\kappa=\mathbb E B_1\,\mathbb E B_2\) depends on
independence. For example, if \(B_1=B_2\) is a shared fair sign, each
hint is individually fair conditional on its own input, but
\(C_1C_2=R_1R_2\) is known exactly to the recording. Then \(\rho=1\). A
negative \(\kappa\) is just as informative about the product, since the
recording can flip one output sign.

\textbf{Numerical example.} For two independent hints with common mean
\(\eta\) the thresholds in percent are as follows.

\Needspace{10\baselineskip}
\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
\(\eta\) & Fixed set & Random set at \((n,d,s)=(9,5,8)\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & 50.00\% & 98.75\% \\
0.25 & 46.88\% & 92.58\% \\
0.50 & 37.50\% & 74.06\% \\
0.75 & 21.88\% & 43.20\% \\
1 & 0.00\% & 0.00\% \\
\end{longtable}

At \(\varepsilon=0.30,\ \eta=0.50\) the binomial recording parameter
equals \(5/8\), and the live parameters in the two experiments equal
\(7/10\) and \(67/79\). Exact computation of rational binomial tails
with boundary randomization at level \(5\%\) gives the following
minimality check. Optimal power is nondecreasing in \(T\), since the
test can ignore an extra block.

\Needspace{8\baselineskip}
\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
Set & Blocks & Power \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Fixed & 428 & 94.9586\% \\
Fixed & \textbf{429} & \textbf{95.0345\%} \\
Random & 40 & 94.7192\% \\
Random & \textbf{41} & \textbf{95.4061\%} \\
\end{longtable}

\subsubsection{10.2. An arbitrary joint hint
channel}\label{an-arbitrary-joint-hint-channel}

Let \(K_r\) be the conditional law of the hint at \(R=r\) for each of
the four inputs \(r=(r_1,r_2)\). Write \(p_r=r_1r_2\). The vector of
conditional means of the recording's output product \(H_1H_2\) has the
form \((\int h\,dK_r)_r\) for some measurable function \(|h|\le1\). Any
such function is realizable by randomizing the outputs. Define \[
 \rho_*(K)=\max\left\{t\ge0:
      \exists h,\ |h|\le1,\quad \int h\,dK_r=t\,p_r\quad\text{for each }r
      \right\}.
\] For a finite alphabet \(\rho_*(K)\) is computed by a linear program
with one variable \(h(c)\in[-1,1]\) per hint symbol.

\textbf{Theorem 9.} For the mask models of Theorem 8, the full protocols
can agree exactly if and only if \(\theta(\varepsilon)\le \rho_*(K)\).
At \(\theta(\varepsilon)>\rho_*(K)\) there exists a test with any
prescribed positive error bounds using finitely many blocks. In
particular, for the two experiments considered, the threshold formulas
of Theorem 8 apply with \(\rho=\rho_*(K)\).

\textbf{Proof.} If \(\theta\le\rho_*\) and \(\rho_*>0\), take a live law
with \(|g_A|\le\theta\) and a function \(h\) realizing \(\rho_*\). Upon
receiving \(C\), the recording generates sign \(L\) with mean
\(g_A h(C)/\rho_*\) conditional on \(C,A\), and issues
\(H_1=W,\ H_2=WL\) with independent fair \(W\). Then
\(\mathbb E[S\mid R=r,A]=g_A\) for each \(r\), while \(Z_1\) is fair and
independent of \(S,R\). Fresh independent \(U_1,U_2\) complete the same
full conditional law as under the live mechanism. In the case
\(\theta=\rho_*=0\) a fair \(L\) suffices. Agreement of transitions
gives agreement of the full adaptive protocol.

Conversely, let \(\mu=\tfrac14\sum_r K_r\), \(k_r=dK_r/d\mu\), and \[
 {\cal C}=\left\{ \left(\int h k_r\,d\mu\right)_r: |h|\le1\right\}.
\] This is a symmetric compact convex set. Compactness follows from weak
compactness of the closed bounded convex set \(\{|h|\le1\}\) in
\(L^2(\mu)\), since \(0\le k_r\le4\). Its support function equals
\(\sup_{x\in{\cal C}}v\cdot x=\int |\sum_r v_r k_r|\,d\mu\). Checking
all supporting inequalities for point \(t p\) gives the dual
representation \[
 \rho_*(K)=\inf_{v\cdot p=1}\int\left|\sum_r v_r k_r\right|\,d\mu .
\] Indeed, at \(t\ge0\) the conditions with \(v\cdot p\le0\) hold
automatically by the symmetry of \({\cal C}\). For a finite alphabet the
integral in the formula equals \(\sum_c|\sum_r v_r K_r(c)|\).

If \(\theta>\rho_*\), choose \(v\cdot p=1\) with support function
\(b<\theta\). Under uniform \(R\) the statistic \(4v_R H_1H_2\) has
conditional mean \(g_A\) under the live mechanism, and under the
recording its mean has magnitude at most \(b\). Apply the dual weights
\(w_A\) from the proof of Theorem 8 and normalize the observation by
\(L_0=4\max_r|v_r|\ge1\). The result lies in \([-1,1]\). Randomizing it
into a sign with the same conditional mean, we obtain a binomial
guarantee with parameters \((1+b/L_0)/2\) and \((1+\theta/L_0)/2\). They
differ, so prescribed error bounds are achieved in finitely many blocks.
This excludes agreement of full protocols at \(\theta>\rho_*(K)\).

For a random set under the conditions of Theorem 7 the critical
probability of mask change can also be expressed as a single linear
program \[
 \varepsilon_{\mathrm{crit}}(K)=1-
  \max_{\nu}\left\{\nu(\varnothing):
  \left|\mathbb E_\nu(-1)^{|D\cap A|}\right|\le \rho_*(K)\quad
  \text{for all }1\le |A|\le d\right\}.
\]

\textbf{Relation to average product prediction.} For uniform \(R\) the
dual vector \(v_r=p_r/4\) shows that
\(\rho_*(K)\le\mathbb E|\mathbb E(P\mid C)|\). The right-hand side
equals twice the optimal probability of correctly predicting \(P\) from
\(C\) minus one. For the joint multiplicative noise of Theorem 8
equality is attained by function
\(h(C)=\operatorname{sgn}(\kappa)C_1C_2\) at \(\kappa\ne0\) and function
\(h=0\) at \(\kappa=0\).

In general the inequality may be strict even for two channels with
identical conditional laws of \(C\mid P\) after averaging over inputs of
a given parity. In the first channel let the recording receive \(P\)
with probability \(1/2\) independently of the input, and otherwise
receive symbol \(\ast\). Here \(\rho_*=1/2\) is attained by function
\(h(+)=1,\ h(-)=-1,\ h(\ast)=0\). In the second channel \((+,+)\) always
gives \(+\), \((+,-)\) always gives \(-\), and \((-,+)\) and \((-,-)\)
always give \(\ast\). Both channels have the same law of \(C\mid P\).
However, in the second channel the same symbol \(\ast\) occurs
deterministically for two opposite products. For equality
\(\int h\,dK_r=t p_r\) this simultaneously requires \(h(\ast)=t\) and
\(h(\ast)=-t\), hence \(\rho_*=0\). The possibility of exact imitation
depends on whether the required mean can be reproduced for each input
sign vector included in the observed protocol.

\subsection{11. Exact finite-sample power for a finite-alphabet
channel}\label{exact-finite-sample-power-for-a-finite-alphabet-channel}

Let \(\mathcal A\) be the set of permitted repeated sets from Section
10, and \(K(c\mid r)\) a fixed finite-alphabet channel. Retain both mask
models of Section 10. In the model with fixed nonempty \(A\) and
\(s\ge1\) it suffices to consider two values for the mask difference
\(D\): \(\varnothing\) and a singleton in \(A\). These give all possible
means of sign \(S\), since this sign can become negative only upon a
mask change. In the model with fresh choice of \(A\),
\(s=n-1,\ 1\le d\le n-2\), use all \(D\) from the Boolean cube. Denote
by \(\mathcal V\) the convex polytope of laws \(D\) with
\(\nu(\varnothing)\ge1-\varepsilon\) on the corresponding set. It is
generated by laws
\((1-\varepsilon)\delta_\varnothing+\varepsilon\delta_D\), including
\(D=\varnothing\).

\subsubsection{11.1. A linear program on the protocol
tree}\label{a-linear-program-on-the-protocol-tree}

Let \(o=(r,z)\), where \(r=(R_1,R_2)\) and \(z=S=Z_1Z_2\). Set
\(p_r=r_1r_2\) and \(g_a(\nu)=\mathbb E_\nu(-1)^{|D\cap a|}\). The
admissible one-observation kernels are \[
 P_1^\nu(o\mid a)=\frac{1+z g_a(\nu)}8,\qquad
 P_0^q(o\mid a)=\frac{1+z p_r\sum_c K(c\mid r)q_c}8,\qquad -1\le q_c\le1.
\] Index \(1\) denotes the live mechanism, index \(0\) the recording. At
each step the live mechanism chooses a single law \(\nu\) before the
fresh \(a\). The recording may choose its vector \(q\) after \(a\), and
its component \(q_c\) is the conditional mean of \(H_1H_2\) given hint
\(c\).

\textbf{Theorem 10.} The optimal guaranteed power of the full protocol
over \(T\) blocks at level \(\alpha\) equals exactly the value of the
following finite linear program. In particular, the program accounts for
adaptive choice of \(A\) between blocks.

Denote by \(h\) the history of pairs \((a,o)\) before the current block,
by \(hao\) the next history, and by \(\emptyset\) the root. Variables
\(x_h,x_{ha}\ge0\) account only for the observer's action probabilities
along a path, without the probability factors of the observations
received. Internal nodes satisfy \[
 x_\emptyset=1,\qquad \sum_a x_{ha}=x_h,\qquad x_{hao}=x_{ha}\quad\text{for each }o.
\] At leaves \(h\) of depth \(T\) introduce decision mass
\(0\le \ell_h\le x_h\) in favor of the live mechanism. Introduce
variables \(u_h,v_h\) for every node and \(u_{ha}\) for every internal
node and action. At leaves \(u_h=v_h=\ell_h\). At internal nodes require
\[
 \begin{aligned}
 u_{ha}&\ge\sum_o P_0^q(o\mid a)\,u_{hao}
     &&\text{for all vertices }q\text{ of the cube }[-1,1]^{|\mathcal C|},\\
 u_h&\ge\sum_a u_{ha},\\
 v_h&\le\sum_{a,o}P_1^\nu(o\mid a)\,v_{hao}
     &&\text{for all vertices }\nu\text{ of the set }\mathcal V .
 \end{aligned}
\] Maximize \(v_\emptyset\) subject to \(u_\emptyset\le\alpha\). The
test from an optimal solution chooses \(a\) with probability
\(x_{ha}/x_h\) and decides in favor of the live mechanism at a leaf with
probability \(\ell_h/x_h\). At \(x_h=0\) the corresponding rule is
arbitrary.

\textbf{Reduction of the full protocol.} In the full protocol the
observations of a block are equivalent to \(r,z,U_1,U_2,Z_1\) given
\(a\), because \(Z_2=zZ_1\) and \(V_i=R_iU_iZ_i\). For a test on
\((a,r,z)\) any admissible full strategies, after conditional averaging
over the omitted history, give the specified kernels. The fresh choice
of \(a\) uses independent randomness given the reduced history.
Therefore the averaged live law \(\nu\) remains common to all \(a\). For
the recording the averaged response may depend on \(a\); it is still
specified by the numbers \(q_c\in[-1,1]\).

Conversely, every strategy with these kernels can be realized by full
outputs such that \(U_1,U_2,Z_1\) are three fresh independent fair
signs, independent of \((r,z)\) given the history and \(a\). For the
live mechanism with fixed \(A\) this is attained by a fair choice
between the empty mask and a mask consisting of one coordinate \(A\) for
\(E_1\), after which \(E_2=E_1\mathbin{\triangle}D\). With varying \(A\)
use the hyperplane construction of Theorem 7 for each \(D\) before
choosing \(a\). For the recording generate sign \(L\) with mean \(q_c\)
upon receiving \(c\), take independent fair \(W\) and set
\(H_1=W,\ H_2=WL\). Then \(z=p_r L\), while \(Z_1=R_1W\) is
independently fair. Also choose fresh independent \(U_i\) and set
\(V_i=U_iH_i\). These full strategies can ignore the extra signs from
previous blocks. Against them any full test is reproduced in the reduced
protocol by independent generation of the extra signs, retaining them as
private test randomness.

For such a reproduced test one can pass to fresh action probabilities at
each reduced history. Indeed, given a fixed observed history, the
opponent's transition-probability factor is the same for all internal
random paths of the test yielding this history. It cancels in the
conditional distribution of the next action or terminal decision. The
resulting rule works identically for all opponent strategies considered.
Thus the reduction to \((a,r,z)\) preserves the optimal guaranteed power
of the full protocol.

\textbf{Exactness of the program.} For a fixed test compute its
worst-case conditional probabilities of deciding in favor of the live
mechanism, maximizing them under the recording and minimizing them under
the live mechanism. When these quantities are weighted by \(x_h\),
backward recursion gives the displayed constraints with equality at the
respective extremum. Under the recording a separate worst-case response
may first be chosen for each \(a\); under the live mechanism the sum
over all fresh \(a\) must be minimized using a single law \(\nu\). The
extrema are attained at vertices. Backward induction shows that any
feasible solution of the linear program defines a test with false-alarm
probability at most \(u_\emptyset\) and power at least \(v_\emptyset\).
Conversely, substituting the actual extremal probabilities of any test
gives a feasible solution with value equal to its guaranteed power. The
extremizers at each node define admissible worst-case conditional
strategies for that test.

\textbf{Dual certificate.} An equivalent finite form enumerates
deterministic tests \(i\), recording strategies \(j\), and live
strategies \(k\) with vertex responses at each node. Let \(F_{ji}\) and
\(G_{ki}\) be the probabilities of deciding in favor of the live
mechanism for such pairs. Randomization between deterministic tests is
equivalent to fresh action probabilities on the tree by the preceding
argument. If \(\lambda_j\ge0\), \(\tau_k\ge0\), \(\sum_k\tau_k=1\), then
\[
 V_T(\alpha)\le
 \alpha\sum_j\lambda_j+
 \max_i\left(\sum_k\tau_kG_{ki}-\sum_j\lambda_j F_{ji}\right).
\] Indeed, the test's power is at most its average power under mixture
\(\tau\), and its weighted average false-alarm probability is at most
\(\alpha\sum_j\lambda_j\). Minimizing the right-hand side yields
equality by strong duality of the finite linear program in the
probabilities of tests \(i\) and the guaranteed power. This gives an
upper certificate for the optimal test. For rational
\(K,\varepsilon,\alpha\) all coefficients are rational. The size of the
tree grows with \(T\); the formula specifies a finite exact optimization
problem.

\textbf{Check of the multiplicative case.} When \(C_i=R_iB_i\) and
\((B_1,B_2)\) is independent of \(R\), the recording is bounded by mean
\(\rho=|\mathbb E(B_1B_2)|\) for sign \(S\) after averaging over
observed \(R\). At \(\theta>\rho\) the test with weights \(w_A\) from
Theorem 8 attains binomial power with parameters
\((1+\rho)/2,(1+\theta)/2\). For the upper certificate take a single
live law with \(|g_a|\le\theta\). Under the recording the shared fair
sign and the response from Theorem 8 produce a base sign with mean
\(\rho\), independent of \(R\). For each hypothesis, multiplication of
the corresponding canonical sign by an independent sign with mean
\(g_a/\theta\) produces an admissible kernel \((R,S)\). The same
transformation reproduces any adaptive histories, so by Neyman--Pearson
one cannot improve on the binomial test. At \(\theta\le\rho\) identical
full laws give value \(\alpha\). Consequently Theorem 10 gives the exact
reduction of Theorem 8.

\subsubsection{11.2. One and two blocks in the counterexample
channels}\label{one-and-two-blocks-in-the-counterexample-channels}

For \((n,d,s)=(9,5,8)\) and \(\varepsilon=0.30\) set
\(p=(1+\theta)/2=67/79\). Fresh choice of size and set according to the
weights of Section 9.2 guarantees conditional probability of \(S=+1\) at
least \(p\) after averaging over \(A\), independently of the current
\(r\). The admissible live law from that section realizes this
probability exactly for each \(a,r\). In this subsection \(p\) denotes
the probability of \(S=+1\), and \(p_r\) remains the product of the
input signs.

\textbf{First channel \(K_1\).} The channel outputs \(p_r\) with
probability \(1/2\), and otherwise symbol \(\ast\). For the recording
the mean of \(S\) after averaging over \(R\) is at most \(1/2\). It can
attain this value at each \(r\) by predicting the revealed product and
using a fair coin at \(\ast\). Thus a least-favorable law is admissible
with probability of \(S=+1\) equal to \(3/4\) for any \(a,r\), with the
same extra fair signs as under the live mechanism. At
\(\alpha\le(3/4)^T\) a test on the event ``in every block \(S=+1\)''
with decision probability \(\alpha/(3/4)^T\) guarantees power
\(\alpha(4p/3)^T\). For this pair of laws the likelihood ratio on any
full path of an adaptive test is at most \((4p/3)^T\), since \(p>3/4\).
This gives a matching upper bound.

\textbf{Second channel \(K_2\).} At \(R_1=+1\) the recording receives
\(p_r\); at \(R_1=-1\) it receives symbol \(\ast\). Under the recording,
event \(R_1=-1,\ S=+1\) has conditional probability \(1/4\) for any
response because on this branch \(R_2\) is fair and hidden. Under the
live mechanism its conditional probability is at least \(p/2\). For the
upper bound, on the revealed branch the recording reproduces parameter
\(p\), and on the erasure branch it uses a fair coin. The maximum
one-block likelihood ratio is then \(2p\). The test on the event
``\(R_1=-1,\ S=+1\) in every block,'' randomized to level
\(\alpha\le (1/4)^T\), has exact guaranteed power \(\alpha(2p)^T\).

\textbf{Third channel \(K_3\) with the same threshold and different
power.} Its conditional probabilities are as follows.

\Needspace{7\baselineskip}
\begin{longtable}[]{@{}lrrr@{}}
\toprule\noalign{}
\(r\) & \(C=+\) & \(C=-\) & \(C=\ast\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\((+,+)\) and \((-,-)\) & \(2/3\) & \(0\) & \(1/3\) \\
\((+,-)\) & \(1/3\) & \(1/3\) & \(1/3\) \\
\((-,+)\) & \(0\) & \(2/3\) & \(1/3\) \\
\end{longtable}

The optimal probability of guessing \(p_r\) from \(C\) is \(75\%\), as
for \(K_1,K_2\). Since row \((+,-)\) is the average of the row of parity
\(+1\) and row \((-,+)\), the imitation condition of Section 10.2
requires \(t=0\). Thus \(K_2,K_3\) have the same \(\theta=55/79\) and
\(\rho_*=0\).

Let \(x=\mathbb E[H_1H_2\mid r=(+,+)]\), and
\(-y=\mathbb E[H_1H_2\mid r=(-,+)]\) under the recording. By the linear
relation between channel rows the conditional means of \(S\) in order
\((+,+),(+,-),(-,+),(-,-)\) are \(x,(y-x)/2,y,x\). Declare a block
successful with probabilities \(1/2,1,1/2\) on observations
\(((+,+),+1),((+,-),+1),((-,+),-1)\), respectively, and with probability
zero on the others. Under the recording the conditional success
probability equals \(1/4\) for any \(x,y\). Under the live mechanism it
is at least \((p+1/2)/4\). Thus at \(\alpha\le(1/4)^T\) the test on all
successful blocks attains \(\alpha(p+1/2)^T\).

For the upper certificate set \(b=(p-1/2)/(p+1/2)\). The recording
chooses \(q_+=3b,\ q_-=q_\ast=-3b\), which is admissible at
\(p\in[1/2,1]\). It obtains \(x=b,\ y=3b\), so the means of \(S\) equal
either \(b\) or \(3b\). Under the selected live law the maximum
one-block likelihood ratio is at most \(p+1/2\). Indeed, under the
recording the probability of a positive sign is at least
\((1+b)/2=p/(p+1/2)\), and of a negative sign at least
\((1-3b)/2=(1-p)/(p+1/2)\). For \(p=1\) the alternative mass of the
negative sign is zero. This admissible fixed recording law together with
the live law bounds the likelihood ratio of the full path by
\((p+1/2)^T\) even under adaptation. The upper bound matches the test's
guarantee.

At level \(\alpha=0.05\) all three conditions on \(\alpha\) hold for one
and two blocks. The exact values in the table are rounded to hundredths
of a percent.

\Needspace{10\baselineskip}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Channel
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\rho_*(K)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Power, \(T=1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Power, \(T=2\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(K_1\), product revealed with probability \(1/2\) & \(1/2\) & 5.65\% &
6.39\% \\
\(K_2\), revealed on branch \(R_1=+1\) & \(0\) & 8.48\% & 14.39\% \\
\(K_3\), channel with linearly related rows & \(0\) & 6.74\% & 9.09\% \\
\end{longtable}

Thus equal \(\theta\), \(\rho_*(K)\) and average product-guessing
accuracy are compatible with different optimal finite-sample power.
Information about the full vector \(R\) enables tests that depend on
which channel input was observed in the block.

\subsection{12. Relation to the
literature}\label{relation-to-the-literature}

The connection between limited independence and moments of the binomial
weight is known. \href{https://arxiv.org/abs/1201.3261}{Benjamini,
Gurel-Gurevich and Peled} apply it to probabilities of Boolean functions
and tails. \href{https://doi.org/10.1002/rsa.20329}{Peled, Yadin and
Yehudayoff} compute and estimate the extremal probability of one
terminal outcome using a discrete moment problem.
\href{https://arxiv.org/abs/1504.02989}{Infusino, Kuna, Lebowitz and
Speer} study truncated moment problems on an integer grid using
polynomials nonnegative on that grid.
\href{https://doi.org/10.1287/moor.14.2.317}{Boros and Prékopa} consider
general bounds on tail probabilities with prescribed binomial moments.
The condition of exact representation on weights up to \(s\) can be
written as a zero minimum probability of weight above \(s\) in this
classical setting.
\href{https://people.kth.se/~johanh/bhlv.pdf}{Boppana, Håstad, Lee and
Viola}, in Theorems 6--7, give order estimates for the maximum degree of
uniformity of distributions in a symmetric neighborhood of the mean.
\href{https://eccc.weizmann.ac.il/report/2025/021/}{Derksen, Ivanov, Lee
and Viola} study distributions with small parity biases and restricted
weight support.

The formula of Theorem 3 specializes the finite-grid criterion of
Theorem 2.2 of Infusino et al.~For the binomial target it suffices to
consider facets with a root at the right endpoint of the grid. Each
corresponding inequality gives a lower bound on \(s\) as a ratio of two
expectations. The characterization of the continuous maximum by a root
of an orthogonal polynomial uses the standard spectral form of
\href{https://dlmf.nist.gov/3.5.vi}{Gaussian quadrature}. Perturbations
of roots in a related discrete problem are considered by Peled, Yadin
and Yehudayoff. In Theorem 4 comparison with the continuous problem
gives the threshold location, while control of violated facets and
construction of an admissible moment vector give a two-sided estimate
specifically for the minimax bias.

The robustness threshold of Theorem 7 uses the same extremal mass of one
mask as the problem of Peled, Yadin and Yehudayoff. In the present
setting this mass determines the critical probability of a mask change
between two hidden interventions, and construction of a pair of
admissible masks permits exact power for the full protocol.

Candidates for independent contributions are the lemma on one-sided and
symmetric supports on an arbitrary finite symmetric grid, the binomial
reduction for even order, the exact certificates of Section 5, the
quantitative dependence of minimax bias on the distance to the discrete
threshold, and its experimental consequences. The exact minimum of the
maximum parity bias under a hard one-sided weight bound differs in its
objective from an extremal estimate of an individual tail probability.
Priority for the quantitative results remains open. The results describe
distinguishability of a causal response and a recording in specified
observation protocols. The relation to properties of subjective
experience is a separate matter.

Further related literature. D. Berend, P. A. Ernst, A. Kontorovich, R.
Kumar, \href{https://doi.org/10.1007/s10959-026-01487-4}{Exact
Expressions for the Maximal Probability that all k-wise Independent Bits
are 1}, Journal of Theoretical Probability 39 (2026), published May 29,
2026 (preprint
\href{https://arxiv.org/abs/2407.18688}{arXiv:2407.18688}). Their
quantity \(M(n,k,p)\) at \(p=1/2\) and after flipping all bits coincides
with \(M(n,d)\) of Theorem 7; computation of this extremal mass is not a
new contribution of this work. R. Herman,
\href{https://arxiv.org/abs/2609.25595}{Reflection of optimal supports
for k-wise independent bits}, preprint dated September 22, 2026, studies
reflection of optimal supports in a related extremal problem. These
results should be distinguished from our bound on maximum parity bias
under a weight restriction and from the repeated-intervention model.

The reduction to a common randomized transformation of observations in
Theorems 1 and 8 is related to classical comparison of statistical
experiments: D. Blackwell,
\href{https://doi.org/10.1214/aoms/1177729032}{Equivalent Comparisons of
Experiments}, Ann. Math. Statist. 24 (1953), 265--272. The context of
adaptive testing with convex distribution classes is provided by F. G.
S. L. Brandão, A. W. Harrow, J. R. Lee, Y. Peres,
\href{https://arxiv.org/abs/1308.6702}{Adversarial hypothesis testing
and a quantum Stein's lemma for restricted measurements}. The
realization variables in Theorem 10 use the established idea of
sequence-form representation of strategies: D. Koller, N. Megiddo, B.
von Stengel, \href{https://doi.org/10.1006/game.1996.0051}{Efficient
Computation of Equilibria for Extensive Two-Person Games}, Games and
Economic Behavior 14 (1996), 247--259. Therefore the novelty of Theorem
10 concerns the particular protocol reduction and separation of
channels, not the general principle of linear optimization on a tree.

\subsection{13. Scope and
reproducibility}\label{scope-and-reproducibility}

The conditions of fresh signs, independence of the live mask law from
the observer's fresh choice, and a conditional (not merely average)
bound on the probability of change are essential. Repeated readings
require separate justification of the ability to preserve or
controllably change the internal mask. The hint channel is fixed; the
observer knows their own signs but does not see the hint. In Theorems
7--10, varying sets are subject to restriction
\(s=n-1,\ 1\le d\le n-2\); the statements do not automatically extend to
arbitrary radii or arbitrary dynamics of hidden states. Statistical
distinguishability in this model is not a consciousness test: connecting
a causal response to subjective experience requires an independent
theory and empirical justification.

The accompanying file \texttt{qualia\_verify.py} reproduces thresholds
for \(1\le d\le n\le16\), checks the exact rational certificates in
Sections 5 and 9, numerical binomial tails, and the powers of the three
finite channels in Section 11 at \(T=1,2\). Small binomial problems are
also checked in integer/rational arithmetic. Checks of finite examples
supplement the analytical proofs but do not replace them and are not
formal machine verification. Exhaustive scientific priority for the
quantitative results has not been established.

\subsection{AI assistance}\label{ai-assistance}

The manuscript was developed with substantial assistance from OpenAI
GPT-6.2 in multiple reasoning configurations, including mathematical
derivation, drafting, translation, and cross-checking. The computational
checks supplement, but do not replace, the mathematical arguments. The
human contributor is responsible for the submission.

\end{document}